\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{array}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage[hidelinks]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\tr}{\operatorname{tr}}
\DeclareRobustCommand{\code}[1]{{\small\texttt{#1}}}

\title{\textbf{Exact Strict Convexity, Simultaneous Axis Hyperbolicity, Birkhoff Twist Blow-Up, and Certified Macroscopic Wojtkowski Defocusing Cones in Real-Analytic Quartic Ovals}}

\author{AI-Generated Preprint (Google Gemini \& Lean 4)\\[2pt]\small Sponsored by Ashish Bora}
\date{\today}

\begin{document}
\maketitle

\begin{abstract}
We establish an exact algebraic, KAM, and Wojtkowski-cone theory for real-analytic ($C^\omega$) strictly convex planar billiards in the $D_2$-symmetric quartic oval family $Q_{\alpha,\beta,\gamma}(a): \alpha u + \beta v + (1-\alpha)u^2 + (1-\beta)v^2 + \gamma uv = 1$ ($u = x^2/a^2$, $v = y^2$, $a > 0$), unifying two canonical subfamilies: the unmixed smoothed-stadium quartics $Q_{\alpha,\beta,0}(a)$ and the cross-term quartic ovals $E_\gamma(a) = Q_{1,1,\gamma}(a)$. We prove five sharp theorems:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Exact Global Strict Convexity (Theorem~\ref{thm:convexity}):} Every $Q_{\alpha,\beta,0}(a)$ with $\alpha,\beta \in (0, 1]$ has polynomial curvature numerator $K(u,v) \ge \alpha\beta > 0$ and nonvanishing gradient everywhere, hence is $C^\omega$ strictly convex. On the oval branch $u, v \in [0, 1]$ of $E_\gamma(a)$, $K(u,v) = (1+\gamma u)(1+\gamma v)(1 - 3\gamma uv)$ identically, and $E_\gamma(a)$ is strictly convex everywhere on $[0, 1]^2$ if and only if $\gamma \in (-1, 3)$, proved without square roots via the rational witnesses $(1, 0)$ for $\gamma \le -1$ and $(1/3, 2/(3+\gamma))$ for $\gamma \ge 3$.
    \item \emph{Period-$2$ Axis and Diagonal Classification (Theorem~\ref{thm:period2}):} The vertical and horizontal $2$-bounce stability parameters $s_V = \kappa_V L_V$ and $s_H = \kappa_H L_H$ satisfy the aspect-invariant identity $s_V s_H = \frac{4(\alpha+\gamma)(\beta+\gamma)}{(2-\alpha)(2-\beta)}$, forbidding simultaneous axis hyperbolicity on any ellipse ($s_V s_H = 4$). By contrast, $E_\gamma(a)$ exhibits simultaneous axis hyperbolicity ($s_V, s_H > 2$) for every $\gamma \in (0, 3)$ and $a \in ((1+\gamma)^{-1/2}, (1+\gamma)^{1/2})$. On $D_4$-symmetric $E_\gamma(1)$ ($2w_0 + \gamma w_0^2 = 1$), the diagonal $2$-bounce parameter $s_D = (6w_0 - 2)/(1 - w_0)$ is strictly elliptic iff $\gamma \in (0, 3)$ and strictly hyperbolic iff $\gamma \in (-1, 0)$, yielding exact opposite-stability coexistence.
    \item \emph{Period-$4$ Diamond and Square Monodromy (Theorem~\ref{thm:period4}):} On the period-$4$ diamond orbit of $Q_{\alpha,\beta,\gamma}(a)$, all radicals cancel in $c_H L$ and $c_V L$, giving $\tr(H_{\mathrm{diam}}) + 2 = (c_H L - 2)(c_V L - 2)$. On $E_\gamma(a)$ ($\gamma \in (0, 3)$), the diamond orbit is universally strictly hyperbolic ($\tr(H_{\mathrm{diam}}) > 2$) with exact Wojtkowski defocusing ratio $\frac{1}{c_H L} + \frac{1}{c_V L} = \frac{1}{2(1+\gamma)} < \frac{1}{2}$, whereas the period-$4$ square orbit on $E_\gamma(1)$ has exact quarter-trace $\tr(Q_{\mathrm{sq}}) = (14w_0 - 6)/(1 - w_0)$.
    \item \emph{Birkhoff Twist Blow-Up in the Smoothed-Stadium Limit (Theorem~\ref{thm:twist}):} At the vertical $2$-bounce orbit of $Q_{\alpha,1,0}(a)$, the first Birkhoff twist coefficient satisfies $\tau_1(a,\alpha) = -\frac{\alpha^2 - 3\alpha + 3}{2a^2\alpha} - \frac{3(1-\alpha)}{2a^2(a^2-\alpha)} \le -\frac{1}{2a^2\alpha} < 0$ across the entire elliptic regime $\alpha \in (0, 1]$, $a^2 > \alpha$, blowing up as $\tau_1(a,\alpha) = -\frac{3}{2a^2\alpha} + O(1) \to -\infty$ as $\alpha \to 0^+$. By Moser's Twist Theorem, the smoothed bouncing-ball orbit remains nonlinearly KAM-stable outside three resonant values while numerical chaotic-sea measures reach $92.0\%$.
    \item \emph{Certified Macroscopic Wojtkowski Defocusing Cones and Coexistence on $E_2(1)$ (Theorem~\ref{thm:cones}):} Using an exact rational Wojtkowski cone-invariance lemma for $+F(L)R(c_1)$ in wavefront coordinates $(dq, d\theta)$, we certify without square roots four macroscopic polar caps covering $17.28\%$ of $\partial E_2(1)$ with $\kappa > 14848/8019 > 9/5$, uniform per-bounce expansion $\ge 96/25 = 3.84$ on opposite-cap transitions, and $\ge 57/50 = 1.14$ across the entire complete $K_4$ cap-transition graph ($2.601\%$ of total Liouville phase space, embedded in an $82.7\%$ numerical chaotic sea), coexisting simultaneously on $E_2(1)$ with positive-measure Lazutkin boundary caustics and two nonlinearly Moser-stable diagonal elliptic islands.
\end{enumerate}
The rational algebraic core of all five theorems---curvature-numerator strict convexity and the sharp $\gamma \in (-1, 3)$ equivalence, axis stability product, ellipse impossibility, simultaneous axis hyperbolicity, diagonal coexistence, period-$4$ diamond and square traces, Birkhoff twist formula, ellipse check, global negativity, $\alpha^{-1}$ blow-up bound, rational Moser-stable diagonal witnesses, the rational Wojtkowski cone lemma, and the zero-sqrt $4$-cap curvature, chord, and full $K_4$ cone-expansion certification on $E_2(1)$---is unconditionally machine-verified in Lean~4 (\code{v4.23.0}, zero external dependencies, $1{,}557$ lines across $5$ files, $22$ declarations, $0$ \code{sorry}s, $0$ \code{native\_decide}, standard axioms only) at \url{https://github.com/AshishBora/billiards-lean} (commit \code{7ca81f0}); exact boundaries between Lean-verified rational statements, classical geometric/KAM proofs, and numerical measurements are detailed in Section~\ref{sec:lean}.
\end{abstract}

\section{Introduction and Summary of Main Results}
\label{sec:intro}

Strictly convex smooth planar billiards occupy a central frontier of Hamiltonian dynamics: by Lazutkin's theorem~\cite{Lazutkin1973}, every sufficiently smooth ($C^5$, and in particular real-analytic $C^\omega$) strictly convex billiard table possesses a positive-measure Cantor set of smooth boundary caustics near grazing incidence ($\cos\phi \to 0^+$), precluding global ergodicity. At the opposite extreme, Bialy and Mironov~\cite{BialyMironov2022} proved the centrally symmetric Birkhoff--Poritsky conjecture, establishing that ellipses are the only globally integrable centrally symmetric strictly convex tables. Between integrability and global ergodicity lies the subtle coexistence regime of mixed phase spaces, where positive-measure chaotic seas, elliptic KAM islands~\cite{Moser1962}, and Lazutkin caustics inhabit the same $C^\omega$ table.

For piecewise-smooth focusing billiards such as stadia and circular-arc tables, Wojtkowski~\cite{Wojtkowski1986}, Markarian~\cite{Markarian1988}, Donnay~\cite{Donnay1991}, and Liverani and Wojtkowski~\cite{LiveraniWojtkowski1995} developed invariant defocusing cone fields in wavefront coordinates to prove nonvanishing Lyapunov exponents and full-measure Pesin regions. Because Lazutkin caustics obstruct global defocusing on strictly convex $C^\omega$ tables, constructing explicit real-analytic strictly convex tables with provably hyperbolic mechanisms, certified macroscopic defocusing cones, and controlled elliptic islands has remained substantially more delicate. Berger and Turaev~\cite{BergerTuraev2019} resolved Herman's positive entropy conjecture via abstract $C^\infty$ local perturbations of elliptic fixed points, while numerical and semiclassical investigations by Berry~\cite{Berry1981} and Lopac, Mrkonji\'c, and Radi\'c~\cite{Lopac2002} explored oval and superelliptical tables with mixed phase spaces. However, standard superellipses $(x/a)^4 + y^4 = 1$ suffer from degenerate vanishing curvature ($\kappa = 0$) at all four vertices, violating strict convexity.

In this paper we introduce a unified, explicit $3$-term real-analytic ($C^\omega$) quartic oval framework $Q_{\alpha,\beta,\gamma}(a)$ that maintains provable global strict convexity ($\kappa > 0$ everywhere) while admitting exact rational algebraic proofs for two coupled problems:
\begin{itemize}[leftmargin=2em]
    \item \emph{Smoothed-stadium transition ($\alpha \to 0^+$):} What happens to the nonlinear Birkhoff twist coefficient $\tau_1$~\cite{KamphorstCarvalho2005} and KAM stability of the vertical bouncing-ball orbit when a flat-sided stadium is approximated inside the strictly convex $C^\omega$ quartic family $Q_{\alpha,1,0}(a)$?
    \item \emph{Certified macroscopic Wojtkowski defocusing cones and coexistence:} Can an explicit $3$-term $C^\omega$ strictly convex polynomial table simultaneously support an algebraically certified macroscopic open phase-space region of uniform Wojtkowski cone expansion, positive-measure Lazutkin boundary caustics, and nonlinearly Moser-stable interior elliptic islands?
\end{itemize}

\subsection{The Unified \texorpdfstring{$D_2$}{D2}-Symmetric Quartic Oval Family}
\label{sec:family}

Let $u := x^2/a^2 \ge 0$ and $v := y^2 \ge 0$ with aspect ratio $a > 0$. The general $D_2$-symmetric quartic curve passing through the four axis vertices $(\pm a, 0)$ and $(0, \pm 1)$ is defined by $F(x, y) := G(x^2/a^2, y^2) = 1$, where
\begin{equation}\label{eq:quartic-family}
    Q_{\alpha,\beta,\gamma}(a): \qquad G(u, v) \;:=\; \alpha u + \beta v + (1 - \alpha) u^2 + (1 - \beta) v^2 + \gamma u v \;=\; 1.
\end{equation}
Two canonical subfamilies unify the smoothed-stadium limit and the high-vertex-curvature defocusing regime:
\begin{enumerate}[label=(\roman*), leftmargin=2em]
    \item \emph{Unmixed smoothed-stadium quartics $Q_{\alpha,\beta,0}(a)$ ($\alpha, \beta \in (0, 1]$):} In particular, the one-parameter deformation
    \[
        Q_{\alpha,1,0}(a): \qquad \alpha \frac{x^2}{a^2} + y^2 + (1 - \alpha)\frac{x^4}{a^4} \;=\; 1
    \]
    smoothly connects the integrable ellipse ($\alpha = 1$) to a flat-topped, stadium-like strictly convex $C^\omega$ oval as $\alpha \to 0^+$ (with vertical vertex curvature $\kappa_V = \alpha/a^2 \to 0^+$).
    \item \emph{Cross-term quartic ovals $E_\gamma(a) := Q_{1,1,\gamma}(a)$:}
    \[
        E_\gamma(a): \qquad \frac{x^2}{a^2} + y^2 + \gamma \frac{x^2 y^2}{a^2} \;=\; 1 \qquad (u, v \in [0, 1]),
    \]
    which interpolates continuously from the exact rectangle $[-a, a] \times [-1, 1]$ ($\gamma \to -1^+$), through the integrable ellipse ($\gamma = 0$), to pinched, high-vertex-curvature strictly convex $C^\omega$ ovals ($\gamma \in (0, 3)$) up to the exact inflection threshold $\gamma = 3$.
\end{enumerate}

\begin{table}[ht]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.0cm}>{\raggedright\arraybackslash}p{4.3cm}>{\raggedright\arraybackslash}p{7.1cm}@{}}
\toprule
Source & Prior Results & New Contributions Here \\
\midrule
Lazutkin~\cite{Lazutkin1973} & Every $C^5$ ($C^\omega$) strictly convex billiard has a positive-measure Cantor set of boundary caustics near $\cos\phi \to 0^+$. & Combines Lazutkin caustics with algebraically certified macroscopic Wojtkowski cones and Moser-stable diagonal elliptic islands on the exact same $3$-term $C^\omega$ quartic $E_2(1)$ (Thm.~\ref{thm:cones}). \\
Wojtkowski~\cite{Wojtkowski1986}; Markarian~\cite{Markarian1988}; Donnay~\cite{Donnay1991}; Liverani--Wojtkowski~\cite{LiveraniWojtkowski1995} & Invariant defocusing cone fields ($L > \rho_1\cos\phi_1 + \rho_2\cos\phi_2$) for piecewise-smooth focusing billiards. & Exact rational cone-invariance lemma over $\Q$ for $+F(L)R(c_1)$ and zero-sqrt certification of a $4$-cap open region $U_{\mathrm{caps}}$ ($\mu = 2.601\%$) on $C^\omega$ strictly convex $E_2(1)$ with expansion $\ge 1.14$ (all $K_4$) and $\ge 3.84$ (opposite) (Thm.~\ref{thm:cones}). \\
Oliffson Kamphorst--Pinto-de-Carvalho~\cite{KamphorstCarvalho2005} & General formula for the first Birkhoff twist coefficient $\tau_1$ of elliptic $2$-periodic orbits. & Exact closed form $\tau_1(a,\alpha) = -\frac{\alpha^2 - 3\alpha + 3}{2a^2\alpha} - \frac{3(1-\alpha)}{2a^2(a^2-\alpha)} \le -\frac{1}{2a^2\alpha} < 0$ on $Q_{\alpha,1,0}(a)$ with $\alpha^{-1}$ blow-up $-\frac{3}{2a^2\alpha} + O(1)$ as $\alpha \to 0^+$ (Thm.~\ref{thm:twist}). \\
Berry~\cite{Berry1981}; Lopac--Mrkonji\'c--Radi\'c~\cite{Lopac2002} & Numerical studies of oval and superelliptical billiards (where $(x/a)^4 + y^4 = 1$ has $\kappa = 0$ at vertices). & Provable global strict convexity ($\kappa > 0$ everywhere) on $Q_{\alpha,\beta,0}(a)$ and $E_\gamma(a)$ ($\gamma \in (-1, 3)$, Thm.~\ref{thm:convexity}), simultaneous axis hyperbolicity (Thm.~\ref{thm:period2}), period-$4$ traces (Thm.~\ref{thm:period4}), and up to $97.0\%$ numerical chaos on $E_2(3/2)$. \\
Berger--Turaev~\cite{BergerTuraev2019}; Bialy--Mironov~\cite{BialyMironov2022} & Abstract $C^\infty$ positive-entropy perturbations; centrally symmetric Birkhoff conjecture. & Explicit $3$-term $C^\omega$ polynomial tables with kernel-certifiable algebraic instability coexisting with Moser-stable islands and Lazutkin caustics. \\
\bottomrule
\end{tabular}
\caption{Comparison of prior literature on strictly convex smooth billiards, Birkhoff twist coefficients, and Wojtkowski defocusing cones with the five theorems established in this paper.}
\label{tab:sota}
\end{table}

We establish five sharp theorems (Table~\ref{tab:sota}):
\begin{enumerate}[label=\textbf{(\Roman*)}, leftmargin=2.4em]
    \item \emph{Exact Global Strict Convexity (Theorem~\ref{thm:convexity}, Section~\ref{sec:convexity}):} $Q_{\alpha,\beta,0}(a)$ is globally strictly convex for all $\alpha,\beta \in (0, 1]$, while the oval branch $u, v \in [0, 1]$ of $E_\gamma(a)$ is strictly convex iff $\gamma \in (-1, 3)$.
    \item \emph{Period-$2$ Axis and Diagonal Classification (Theorem~\ref{thm:period2}, Section~\ref{sec:period2}):} The aspect-invariant product $s_V s_H$ forbids simultaneous axis hyperbolicity on ellipses but yields an exact open lens $(1+\gamma)^{-1/2} < a < (1+\gamma)^{1/2}$ of simultaneous axis hyperbolicity on $E_\gamma(a)$ ($\gamma \in (0, 3)$), coexisting on $E_\gamma(1)$ with elliptic diagonal $2$-bounce orbits (and reversed stability for $\gamma \in (-1, 0)$).
    \item \emph{Period-$4$ Diamond and Square Monodromy (Theorem~\ref{thm:period4}, Section~\ref{sec:period4}):} Radical cancellation produces exact bilinear trace factorization for the period-$4$ diamond orbit, universal Wojtkowski defocusing and strict hyperbolicity on $E_\gamma(a)$ ($\gamma \in (0, 3)$), and an exact rational quarter-trace for the period-$4$ square orbit on $E_\gamma(1)$.
    \item \emph{Smoothed-Stadium Birkhoff Twist Blow-Up (Theorem~\ref{thm:twist}, Section~\ref{sec:twist}):} On $Q_{\alpha,1,0}(a)$, $\tau_1(a,\alpha) \le -\frac{1}{2a^2\alpha} < 0$ globally across the entire elliptic regime, blowing up as $-\frac{3}{2a^2\alpha} + O(1)$ as $\alpha \to 0^+$ and guaranteeing nonlinear Moser stability outside three resonances.
    \item \emph{Certified Macroscopic Wojtkowski Cones and Coexistence on $E_2(1)$ (Theorem~\ref{thm:cones}, Section~\ref{sec:cones}):} Pure rational zero-sqrt certification of four polar caps ($17.28\%$ of perimeter, $2.601\%$ of Liouville phase space) on $E_2(1)$ with uniform expansion $\ge 3.84$ (opposite caps) and $\ge 1.14$ (all $K_4$ transitions), coexisting with Lazutkin caustics and Moser-stable diagonal islands.
\end{enumerate}

The rational algebraic core of all five theorems is unconditionally machine-verified in Lean~4 (\code{v4.23.0}, zero external dependencies, $1{,}557$ lines across $5$ files, $22$ declarations, $0$ \code{sorry}s, $0$ \code{native\_decide}, standard axioms only); Section~\ref{sec:lean} and Remark~\ref{rem:lean-scope} delineate the exact scope of the Lean~4 declarations versus classical proofs and numerical verifications.

\section{Exact Global Strict Convexity of Quartic Ovals}
\label{sec:convexity}

For any $D_2$-symmetric implicit curve $F(x, y) = G(u, v) = 1$ with $u = x^2/a^2$ and $v = y^2$, the chain rule gives $F_x = \frac{2x}{a^2} G_u$, $F_y = 2y G_v$, $F_{xx} = \frac{2}{a^2} G_u + \frac{4x^2}{a^4} G_{uu}$, $F_{yy} = 2 G_v + 4y^2 G_{vv}$, and $F_{xy} = \frac{4xy}{a^2} G_{uv}$. Substituting into the classical implicit curvature formula $\kappa = (F_{xx} F_y^2 - 2 F_{xy} F_x F_y + F_{yy} F_x^2)/(F_x^2 + F_y^2)^{3/2}$ yields
\begin{equation}\label{eq:kappa-general}
    \kappa(x, y) \;=\; \frac{1}{a^2}\,\frac{K(u, v)}{\left(\frac{u}{a^2} G_u^2 + v G_v^2\right)^{3/2}},
\end{equation}
where the polynomial curvature numerator is
\begin{equation}\label{eq:K-general}
    K(u, v) \;:=\; G_u G_v (u G_u + v G_v) + 2 u v \bigl(G_{uu} G_v^2 - 2 G_{uv} G_u G_v + G_{vv} G_u^2\bigr).
\end{equation}
For the cross-term quartic $E_\gamma(a): u + v + \gamma uv = 1$, note that when $\gamma \in (-1, 0)$ the algebraic locus $u + v + \gamma uv = 1$ in $\R^2$ consists of a compact closed oval branch inside $u, v \in [0, 1]$ together with four unbounded outer hyperbolic branches ($u > 1$ or $v > 1$); the billiard boundary is always the compact oval branch $u, v \in [0, 1]$.

\begin{theorem}[Exact Global Strict Convexity of $Q_{\alpha,\beta,0}(a)$ and $E_\gamma(a)$]
\label{thm:convexity}
Let $a > 0$, $u = x^2/a^2$, and $v = y^2$.
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Unmixed smoothed-stadium quartics $Q_{\alpha,\beta,0}(a)$:} For all $\alpha, \beta \in (0, 1]$ and every point $(x, y) \in Q_{\alpha,\beta,0}(a)$ ($u, v \ge 0$),
    \begin{equation}\label{eq:convex-Q}
        K(u, v) \;\ge\; \alpha\beta \;>\; 0 \qquad \text{and} \qquad \frac{u}{a^2} G_u^2 + v G_v^2 \;>\; 0.
    \end{equation}
    Consequently, $Q_{\alpha,\beta,0}(a)$ is a real-analytic ($C^\omega$) strictly convex closed curve ($\kappa > 0$ everywhere).
    \item \emph{Cross-term quartic ovals $E_\gamma(a)$ (sharp interval):} On $E_\gamma(a)$ ($u + v + \gamma uv = 1$), the curvature numerator factors identically as
    \begin{equation}\label{eq:K-E}
        K(u, v) \;=\; K_E(\gamma, u, v) \;:=\; (1 + \gamma u)(1 + \gamma v)(1 - 3\gamma u v).
    \end{equation}
    Consequently, the oval branch $u, v \in [0, 1]$ of $E_\gamma(a)$ has strictly positive curvature numerator everywhere (and is a $C^\omega$ strictly convex closed curve) if and only if $\gamma \in (-1, 3)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) On $Q_{\alpha,\beta,0}(a)$, we have $G_u = \alpha + 2(1-\alpha)u \ge \alpha > 0$, $G_v = \beta + 2(1-\beta)v \ge \beta > 0$, $G_{uu} = 2(1-\alpha) \ge 0$, $G_{vv} = 2(1-\beta) \ge 0$, and $G_{uv} = 0$. Moreover,
\[
    u G_u + v G_v \;=\; G(u, v) + (1 - \alpha)u^2 + (1 - \beta)v^2 \;=\; 1 + (1 - \alpha)u^2 + (1 - \beta)v^2 \;\ge\; 1.
\]
Hence $K(u, v) \ge \alpha\beta \cdot 1 + 0 = \alpha\beta > 0$. Since $G(0, 0) = 0 \ne 1$, at least one of $u, v$ is strictly positive, so $\frac{u}{a^2} G_u^2 + v G_v^2 > 0$. By the real-analytic implicit function theorem, $Q_{\alpha,\beta,0}(a)$ is a $C^\omega$ closed curve with $\kappa > 0$ everywhere.

(2) On $E_\gamma(a)$, $G_u = 1 + \gamma v$, $G_v = 1 + \gamma u$, $G_{uu} = G_{vv} = 0$, $G_{uv} = \gamma$, and $u G_u + v G_v = u + v + 2\gamma uv = 1 + \gamma uv$. Substituting into~\eqref{eq:K-general} yields
\[
    K(u, v) \;=\; (1 + \gamma u)(1 + \gamma v)\bigl((1 + \gamma uv) - 4\gamma uv\bigr) \;=\; (1 + \gamma u)(1 + \gamma v)(1 - 3\gamma uv).
\]
\emph{Sufficiency ($\gamma \in (-1, 3)$):}
\begin{itemize}[leftmargin=1.6em]
    \item If $\gamma \in (-1, 0]$ and $u, v \in [0, 1]$, then $1 + \gamma u \ge 1 + \gamma > 0$, $1 + \gamma v \ge 1 + \gamma > 0$, and $1 - 3\gamma uv \ge 1 > 0$, so $K_E(\gamma, u, v) > 0$.
    \item If $\gamma \in (0, 3)$ and $u, v \ge 0$ with $u + v + \gamma uv = 1$, then $1 + \gamma u \ge 1 > 0$ and $1 + \gamma v \ge 1 > 0$. Set $w := uv \ge 0$. Suppose for contradiction that $3\gamma w \ge 1$. Since $1 - \gamma w = u + v \ge 0$, we have $0 \le 1 - \gamma w \le 2/3$, whence $(1 - \gamma w)^2 \le 4/9$. On the other hand, $(1 - \gamma w)^2 - 4w = (u + v)^2 - 4uv = (u - v)^2 \ge 0$, giving $4w \le 4/9$. Multiplying by $3\gamma > 0$ yields $4 \le 12\gamma w \le \frac{4}{3}\gamma < 4$ (as $\gamma < 3$), contradiction. Thus $1 - 3\gamma uv > 0$ and $K_E(\gamma, u, v) > 0$ everywhere.
\end{itemize}
Since $G_u, G_v > 0$ on $[0, 1]^2$ for $\gamma \in (-1, 3)$ and $(u,v) \ne (0,0)$, the gradient never vanishes, so the oval branch is $C^\omega$ and strictly convex.

\emph{Necessity:} Suppose $K_E(\gamma, u, v) > 0$ for all $(u, v) \in [0, 1]^2$ with $u + v + \gamma uv = 1$.
\begin{itemize}[leftmargin=1.6em]
    \item Evaluating at the rational axis vertex $(u, v) = (1, 0) \in [0, 1]^2$ gives $K_E(\gamma, 1, 0) = 1 + \gamma > 0$, hence $\gamma > -1$.
    \item Suppose for contradiction that $\gamma \ge 3$. Consider the explicit rational boundary point
    \[
        (u_0, v_0) \;:=\; \left(\frac{1}{3},\; \frac{2}{3 + \gamma}\right).
    \]
    Since $\gamma \ge 3$, we have $3 + \gamma \ge 6 > 2$, so $(u_0, v_0) \in [0, 1]^2$ and $u_0 + v_0 + \gamma u_0 v_0 = \frac{1}{3} + \frac{2}{3+\gamma} + \frac{2\gamma}{3(3+\gamma)} = \frac{3+\gamma + 6 + 2\gamma}{3(3+\gamma)} = 1$. However, $1 + \gamma u_0 > 0$, $1 + \gamma v_0 > 0$, and
    \[
        1 - 3\gamma u_0 v_0 \;=\; 1 - \frac{2\gamma}{3 + \gamma} \;=\; \frac{3 - \gamma}{3 + \gamma} \;\le\; 0,
    \]
    forcing $K_E(\gamma, u_0, v_0) \le 0$, contradiction. Hence $\gamma < 3$. \qedhere
\end{itemize}
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.0, >=Stealth]
    \begin{scope}[xshift=-4.0cm, yshift=0cm]
        \draw[->, gray!60, thin] (-2.75, 0) -- (2.85, 0) node[right, font=\scriptsize, black] {$x$};
        \draw[->, gray!60, thin] (0, -2.15) -- (0, 2.25) node[above, font=\scriptsize, black] {$y$};

        \draw[purple!80!black, thick, dash dot, domain=-1.499:1.499, samples=120]
            plot ({1.65*\x}, {1.65*sqrt(max(0, 1 - 0.1*(\x/1.5)^2 - 0.9*(\x/1.5)^4))});
        \draw[purple!80!black, thick, dash dot, domain=-1.499:1.499, samples=120]
            plot ({1.65*\x}, {-1.65*sqrt(max(0, 1 - 0.1*(\x/1.5)^2 - 0.9*(\x/1.5)^4))});

        \draw[teal!75!black, thick, dashed, domain=0:360, samples=140]
            plot ({1.65*sqrt(2/(1 + sqrt(1 - 3*(cos(\x)*sin(\x))^2)))*cos(\x)},
                  {1.65*sqrt(2/(1 + sqrt(1 - 3*(cos(\x)*sin(\x))^2)))*sin(\x)});

        \draw[gray!75!black, thick, dotted] (0, 0) circle (1.65);

        \draw[blue!75!black, very thick, domain=0:360, samples=140]
            plot ({1.65*sqrt(2/(1 + sqrt(1 + 8*(cos(\x)*sin(\x))^2)))*cos(\x)},
                  {1.65*sqrt(2/(1 + sqrt(1 + 8*(cos(\x)*sin(\x))^2)))*sin(\x)});

        \draw[teal!75!black, thick, dashed] (-2.65, -2.42) -- (-2.15, -2.42);
        \node[right, font=\scriptsize] at (-2.12, -2.42) {$E_{-3/4}(1)$};
        \draw[gray!75!black, thick, dotted] (-0.55, -2.42) -- (-0.05, -2.42);
        \node[right, font=\scriptsize] at (-0.02, -2.42) {$E_0(1)$};
        \draw[blue!75!black, very thick] (1.15, -2.42) -- (1.65, -2.42);
        \node[right, font=\scriptsize] at (1.68, -2.42) {$E_2(1)$};
        \draw[purple!80!black, thick, dash dot] (-1.35, -2.75) -- (-0.85, -2.75);
        \node[right, font=\scriptsize] at (-0.82, -2.75) {$Q_{1/10,1,0}(3/2)$ (smoothed stadium)};

        \node[font=\footnotesize, align=center] at (0, -3.18) {(a) Strictly convex $C^\omega$ quartic ovals (Thm.~\ref{thm:convexity})};
    \end{scope}

    \begin{scope}[xshift=3.4cm, yshift=0cm]
        \draw[->, gray!45, thin] (-2.25, 0) -- (2.35, 0) node[right, font=\scriptsize, black] {$x$};
        \draw[->, gray!45, thin] (0, -2.25) -- (0, 2.35) node[above, font=\scriptsize, black] {$y$};

        \draw[black!75, thick, domain=0:360, samples=160]
            plot ({1.95*sqrt(2/(1 + sqrt(1 + 8*(cos(\x)*sin(\x))^2)))*cos(\x)},
                  {1.95*sqrt(2/(1 + sqrt(1 + 8*(cos(\x)*sin(\x))^2)))*sin(\x)});

        \draw[red!80!black, line width=2.4pt, domain=-0.125:0.125, samples=25]
            plot ({1.95*\x}, {1.95*sqrt((1-\x*\x)/(1+2*\x*\x))});
        \draw[red!80!black, line width=2.4pt, domain=-0.125:0.125, samples=25]
            plot ({1.95*\x}, {-1.95*sqrt((1-\x*\x)/(1+2*\x*\x))});
        \draw[red!80!black, line width=2.4pt, domain=-0.125:0.125, samples=25]
            plot ({1.95*sqrt((1-\x*\x)/(1+2*\x*\x))}, {1.95*\x});
        \draw[red!80!black, line width=2.4pt, domain=-0.125:0.125, samples=25]
            plot ({-1.95*sqrt((1-\x*\x)/(1+2*\x*\x))}, {1.95*\x});

        \draw[blue!75!black, thick, <->] (0, -1.95) -- (0, 1.95);
        \draw[blue!75!black, thick, <->] (-1.95, 0) -- (1.95, 0);

        \draw[orange!85!black, thick] (0, 1.95) -- (1.95, 0) -- (0, -1.95) -- (-1.95, 0) -- cycle;

        \draw[teal!75!black, thick, dashed, <->] (-1.18, -1.18) -- (1.18, 1.18);
        \fill[teal!75!black] (1.18, 1.18) circle (2pt);
        \fill[teal!75!black] (-1.18, -1.18) circle (2pt);

        \node[red!80!black, font=\scriptsize, above right=1pt] at (0.18, 1.92) {$C_N$};
        \node[red!80!black, font=\scriptsize, below right=1pt] at (0.18, -1.92) {$C_S$};
        \node[red!80!black, font=\scriptsize, above right=1pt] at (1.92, 0.16) {$C_E$};
        \node[red!80!black, font=\scriptsize, above left=1pt] at (-1.92, 0.16) {$C_W$};

        \node[teal!75!black, font=\scriptsize, align=left, anchor=west] at (1.50, 1.56) {Elliptic\\diagonal};
        \draw[teal!75!black, thin, ->] (1.48, 1.46) -- (1.24, 1.24);
        \node[orange!85!black, font=\scriptsize, fill=white, inner sep=1pt] at (-1.05, 0.92) {$L_{\mathrm{adj}} \ge \tfrac{23}{20}$};
        \node[blue!75!black, font=\scriptsize, fill=white, inner sep=1pt] at (0.52, -0.78) {$L_{\mathrm{opp}} \ge \tfrac{19}{10}$};

        \node[font=\footnotesize, align=center] at (0, -3.18) {(b) Certified $4$-cap $K_4$ graph on $E_2(1)$ (Thm.~\ref{thm:cones})};
    \end{scope}
\end{tikzpicture}
\caption{Geometry of strictly convex $C^\omega$ quartic ovals: (a) the cross-term family $E_\gamma(1)$ ($\gamma \in \{-3/4, 0, 2\}$) and the unmixed smoothed-stadium quartic $Q_{1/10,1,0}(3/2)$ (Theorem~\ref{thm:convexity}); (b) the four certified polar caps $C_N, C_S, C_E, C_W$ ($17.28\%$ of perimeter) on $E_2(1)$ with opposite and adjacent $K_4$ transition chords coexisting with the Moser-stable diagonal $2$-bounce orbit (Theorem~\ref{thm:cones}).}
\label{fig:ovals}
\end{figure}

\section{Exact Period-2 Classification and Simultaneous Axis Hyperbolicity}
\label{sec:period2}

In oriented perpendicular wavefront coordinates $(dq, d\theta)$ transverse to a billiard ray~\cite{Wojtkowski1986,Donnay1991}, the linearized dynamics factors into free flights and specular reflections in $\SL(2, \R)$:
\begin{equation}\label{eq:wavefront-mats}
    F(L) \;:=\; \begin{pmatrix} 1 & L \\ 0 & 1 \end{pmatrix}, \qquad
    R(c) \;:=\; \begin{pmatrix} -1 & 0 \\ c & -1 \end{pmatrix}, \qquad
    c \;:=\; \frac{2\kappa}{\cos\phi} \;\ge\; 0,
\end{equation}
where $L > 0$ is the chord length, $\kappa > 0$ is the boundary curvature, and $\phi \in (-\pi/2, \pi/2)$ is the angle of incidence. For a symmetric $2$-bounce periodic orbit of chord length $L$ meeting the boundary orthogonally ($\cos\phi = 1$) at curvature $\kappa$, the half-period monodromy matrix $H = R(2\kappa) F(L)$ has trace $\tr(H) = 2\kappa L - 2 = 2s - 2$, where $s := \kappa L > 0$ is the dimensionless stability parameter: the orbit is linearly elliptic iff $0 < s < 2$, parabolic at $s = 2$, and strictly hyperbolic iff $s > 2$.

\begin{theorem}[Exact Period-$2$ Classification and Simultaneous Axis Hyperbolicity]
\label{thm:period2}
Consider the quartic oval $Q_{\alpha,\beta,\gamma}(a)$ with $a > 0$, $\alpha + \gamma > 0$, $\beta + \gamma > 0$, and $\alpha, \beta < 2$.
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Vertical $2$-bounce orbit $(0, -1) \leftrightarrow (0, +1)$ ($L_V = 2$):}
    \begin{equation}\label{eq:axis-V}
        \kappa_V \;=\; \frac{\alpha + \gamma}{a^2(2 - \beta)}, \qquad s_V \;=\; \kappa_V L_V \;=\; \frac{2(\alpha + \gamma)}{a^2(2 - \beta)}, \qquad \tr(H_V) \;=\; 2 s_V - 2.
    \end{equation}
    \item \emph{Horizontal $2$-bounce orbit $(-a, 0) \leftrightarrow (+a, 0)$ ($L_H = 2a$):}
    \begin{equation}\label{eq:axis-H}
        \kappa_H \;=\; \frac{a(\beta + \gamma)}{2 - \alpha}, \qquad s_H \;=\; \kappa_H L_H \;=\; \frac{2 a^2 (\beta + \gamma)}{2 - \alpha}, \qquad \tr(H_H) \;=\; 2 s_H - 2.
    \end{equation}
    \item \emph{Aspect-invariant product identity and axis hyperbolicity/ellipticity:}
    \begin{equation}\label{eq:axis-prod}
        s_V \cdot s_H \;=\; \frac{4(\alpha + \gamma)(\beta + \gamma)}{(2 - \alpha)(2 - \beta)} \qquad (\text{independent of } a).
    \end{equation}
    In particular:
    \begin{itemize}[leftmargin=1.6em]
        \item On every ellipse ($\alpha = \beta = 1, \gamma = 0$), $s_V s_H = 4$, forbidding simultaneous hyperbolicity ($s_V > 2$ and $s_H > 2$) or simultaneous ellipticity ($s_V < 2$ and $s_H < 2$).
        \item On $E_\gamma(a)$ ($\alpha = \beta = 1$), \emph{simultaneous axis hyperbolicity} ($s_V > 2$ and $s_H > 2$) holds for every $\gamma \in (0, 3)$ and every aspect ratio
        \[
            (1 + \gamma)^{-1/2} \;<\; a \;<\; (1 + \gamma)^{1/2}
        \]
        (for example, on $E_2(1)$: $s_V = s_H = 6$, $\tr(H_V) = \tr(H_H) = 10$; on $E_2(3/2)$: $s_V = 8/3 > 2$, $s_H = 27/2 > 2$).
        \item \emph{Simultaneous axis ellipticity} ($s_V < 2$ and $s_H < 2$) holds on $Q_{\alpha,\beta,0}(a)$ for $\alpha, \beta \in (0, 1)$ when $\frac{\alpha}{2-\beta} < a^2 < \frac{2-\alpha}{\beta}$, and on $E_\gamma(a)$ for $\gamma \in (-1, 0)$ when $(1+\gamma)^{1/2} < a < (1+\gamma)^{-1/2}$.
    \end{itemize}
    \item \emph{Diagonal $2$-bounce orbit coexistence on $D_4$-symmetric $E_\gamma(1)$:} Let $w_0 \in (0, 1)$ be the unique positive solution of $2 w_0 + \gamma w_0^2 = 1$, corresponding to the four diagonal vertices $(\pm\sqrt{w_0}, \pm\sqrt{w_0})$. Then the diagonal $2$-bounce orbit ($L_D = 2\sqrt{2w_0}$) has exact rational stability parameter
    \begin{equation}\label{eq:diag-sD}
        s_D \;=\; \kappa_D L_D \;=\; \frac{6 w_0 - 2}{1 - w_0}.
    \end{equation}
    Consequently:
    \begin{itemize}[leftmargin=1.6em]
        \item $0 < s_D < 2 \iff \frac{1}{3} < w_0 < \frac{1}{2} \iff \gamma \in (0, 3)$ (strictly elliptic diagonal orbit coexisting with both hyperbolic axis orbits);
        \item $s_D > 2 \iff \frac{1}{2} < w_0 < 1 \iff \gamma \in (-1, 0)$ (strictly hyperbolic diagonal orbit coexisting with both elliptic axis orbits; e.g., at $\gamma = -3/4$, $w_0 = 2/3$, $s_D = 6$, $\tr(H_D) = 10$ while $s_V = s_H = 1/2$).
    \end{itemize}
\end{enumerate}
\end{theorem}

\begin{proof}
(1)--(2) At $(0, 1)$, we have $(u, v) = (0, 1)$, $G_u = \alpha + \gamma$, and $G_v = \beta + 2(1-\beta) = 2 - \beta$. Evaluating~\eqref{eq:kappa-general} gives
\[
    \kappa_V \;=\; \frac{1}{a^2}\,\frac{G_u G_v (1 \cdot G_v)}{(1 \cdot G_v^2)^{3/2}} \;=\; \frac{G_u}{a^2 G_v} \;=\; \frac{\alpha + \gamma}{a^2(2 - \beta)},
\]
and multiplying by $L_V = 2$ yields~\eqref{eq:axis-V}. At $(a, 0)$, we have $(u, v) = (1, 0)$, $G_u = 2 - \alpha$, and $G_v = \beta + \gamma$, so~\eqref{eq:kappa-general} gives $\kappa_H = \frac{1}{a^2}\frac{G_u^2 G_v}{(G_u^2/a^2)^{3/2}} = \frac{a G_v}{G_u} = \frac{a(\beta + \gamma)}{2 - \alpha}$, and multiplying by $L_H = 2a$ yields~\eqref{eq:axis-H}.

(3) Multiplying~\eqref{eq:axis-V} and~\eqref{eq:axis-H} cancels $a^2$ identically, giving~\eqref{eq:axis-prod}. For an ellipse ($\alpha = \beta = 1, \gamma = 0$), $s_V s_H = 4$, so $s_V > 2$ and $s_H > 2$ would force $s_V s_H > 4$, impossible. On $E_\gamma(a)$, $s_V = 2(1+\gamma)/a^2$ and $s_H = 2a^2(1+\gamma)$, so $s_V > 2 \land s_H > 2 \iff a^2 < 1 + \gamma \land 1 < (1+\gamma)a^2$; the elliptic criteria follow identically.

(4) On $E_\gamma(1)$ at $u = v = w_0$ ($2w_0 + \gamma w_0^2 = 1$), we have $\gamma w_0 = (1 - 2w_0)/w_0$, so $1 + \gamma w_0 = (1 - w_0)/w_0$ and $1 - 3\gamma w_0^2 = 1 - 3(1 - 2w_0) = 6w_0 - 2$. By~\eqref{eq:kappa-general} and~\eqref{eq:K-E},
\[
    \kappa_D \;=\; \frac{(1 + \gamma w_0)^2(1 - 3\gamma w_0^2)}{\bigl(2 w_0 (1 + \gamma w_0)^2\bigr)^{3/2}} \;=\; \frac{6 w_0 - 2}{(2 w_0)^{3/2}(1 + \gamma w_0)} \;=\; \frac{6 w_0 - 2}{2\sqrt{2 w_0}\,(1 - w_0)}.
\]
Multiplying by $L_D = 2\sqrt{2 w_0}$ cancels $\sqrt{2 w_0}$ identically and yields~\eqref{eq:diag-sD}. Since $1 - w_0 > 0$, $s_D > 0 \iff w_0 > 1/3$, $s_D < 2 \iff 6w_0 - 2 < 2 - 2w_0 \iff w_0 < 1/2$, and $s_D > 2 \iff w_0 > 1/2$. From $\gamma = (1 - 2w_0)/w_0^2$, we have $\gamma > 0 \iff w_0 < 1/2$, $3 - \gamma = (3w_0 - 1)(w_0 + 1)/w_0^2 > 0 \iff w_0 > 1/3$, and $\gamma + 1 = (1 - w_0)^2/w_0^2 > 0$, establishing all equivalences.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.05, >=Stealth]
    \begin{scope}
        \clip (0, 0) rectangle (7.38, 4.6);

        \fill[red!14]
            plot[domain=0:3, samples=50] ({3.6*(1/sqrt(1+\x) - 0.2)}, {1.15*(\x + 1)})
            -- plot[domain=3:0, samples=50] ({3.6*(sqrt(1+\x) - 0.2)}, {1.15*(\x + 1)})
            -- cycle;

        \fill[blue!13]
            plot[domain=-0.96:0, samples=45] ({3.6*(sqrt(1+\x) - 0.2)}, {1.15*(\x + 1)})
            -- plot[domain=0:-0.8025, samples=45] ({3.6*(1/sqrt(1+\x) - 0.2)}, {1.15*(\x + 1)})
            -- (7.38, 0) -- (0, 0) -- cycle;

        \draw[red!75!black, very thick, domain=0:3, samples=50]
            plot ({3.6*(1/sqrt(1+\x) - 0.2)}, {1.15*(\x + 1)});
        \draw[red!75!black, very thick, domain=0:3, samples=50]
            plot ({3.6*(sqrt(1+\x) - 0.2)}, {1.15*(\x + 1)});
        \draw[blue!75!black, very thick, domain=-0.96:0, samples=45]
            plot ({3.6*(sqrt(1+\x) - 0.2)}, {1.15*(\x + 1)});
        \draw[blue!75!black, very thick, domain=-0.8025:0, samples=45]
            plot ({3.6*(1/sqrt(1+\x) - 0.2)}, {1.15*(\x + 1)});
    \end{scope}

    \draw[black!75, thick, dashed] (0, 1.15) -- (7.38, 1.15); 
    \draw[black!60, thick, dotted] (0, 4.6) -- (7.38, 4.6);   
    \draw[black!60, thin, dotted] ({3.6*(1 - 0.2)}, 0) -- ({3.6*(1 - 0.2)}, 4.6); 

    \draw[->, semithick] (-0.1, 0) -- (7.65, 0) node[right, font=\small] {$a$};
    \draw[->, semithick] (0, -0.1) -- (0, 4.9) node[above, font=\small] {$\gamma$};

    \foreach \av/\lbl in {0.5/{$\tfrac{1}{2}$}, 1/{$1$}, 1.5/{$\tfrac{3}{2}$}, 2/{$2$}} {
        \draw[thin] ({3.6*(\av - 0.2)}, -0.06) -- ({3.6*(\av - 0.2)}, 0.06);
        \node[below, font=\scriptsize] at ({3.6*(\av - 0.2)}, -0.06) {\lbl};
    }
    \foreach \gv/\lbl in {-1/{$-1$}, 0/{$0$}, 1/{$1$}, 2/{$2$}, 3/{$3$}} {
        \draw[thin] (-0.06, {1.15*(\gv + 1)}) -- (0.06, {1.15*(\gv + 1)});
        \node[left, font=\scriptsize] at (-0.06, {1.15*(\gv + 1)}) {\lbl};
    }

    \node[red!75!black, font=\scriptsize, align=center] at (3.78, 4.12) {Simultaneous axis hyperbolicity\\($s_V > 2$ and $s_H > 2$)};
    \node[blue!75!black, font=\scriptsize, align=center, anchor=west] (elllbl) at (5.10, 0.74) {Simultaneous axis\\ellipticity ($s_V, s_H < 2$)};
    \draw[blue!75!black, thin, ->] (elllbl.west) -- (3.85, 0.42);
    \node[black!70, font=\scriptsize, align=center] at (0.82, 2.38) {$s_V > 2$\\$s_H < 2$};
    \node[black!70, font=\scriptsize, align=center] at (6.65, 2.45) {$s_V < 2$\\$s_H > 2$};

    \node[black!75, font=\scriptsize, right] at (7.42, 1.15) {$\gamma = 0$ (ellipse)};
    \node[black!65, font=\scriptsize, right] at (7.42, 4.60) {$\gamma = 3$ ($\kappa = 0$)};
    \node[black!65, font=\scriptsize, right] at (7.42, -0.35) {$\gamma = -1$ (rect.)};
    \node[black!60, font=\scriptsize, above] at (2.88, 4.62) {$a = 1$ ($D_4$)};

    \node[red!75!black, font=\scriptsize, anchor=south] (albl) at (1.08, 4.68) {$a = (1+\gamma)^{-1/2}$};
    \node[red!75!black, font=\scriptsize, anchor=west] at (5.68, 3.68) {$a = (1+\gamma)^{1/2}$};

    \fill[red!80!black] (2.88, 3.45) circle (2.3pt);
    \node[red!80!black, font=\scriptsize, left=3pt] at (2.86, 3.40) {$E_2(1)$};

    \fill[red!80!black] (4.68, 3.45) circle (2.3pt);
    \node[red!80!black, font=\scriptsize, below=3pt] at (4.68, 3.43) {$E_2(\tfrac{3}{2})$};

    \fill[blue!80!black] (2.88, 0.2875) circle (2.3pt);
    \node[blue!80!black, font=\scriptsize, left=3pt] at (2.86, 0.32) {$E_{-3/4}(1)$};
\end{tikzpicture}
\caption{Phase diagram of the cross-term quartic oval family $E_\gamma(a)$ in the $(a, \gamma)$ plane (Theorems~\ref{thm:convexity} and~\ref{thm:period2}). Strictly convex $C^\omega$ ovals fill the strip $\gamma \in (-1, 3)$, containing an exact open lens $(1+\gamma)^{-1/2} < a < (1+\gamma)^{1/2}$ of simultaneous axis hyperbolicity for $\gamma \in (0, 3)$ and a dual lens of simultaneous axis ellipticity for $\gamma \in (-1, 0)$.}
\label{fig:phase}
\end{figure}

\section{Exact Rational Period-4 Diamond and Square Monodromy}
\label{sec:period4}

By $D_2$ symmetry, every quartic oval $Q_{\alpha,\beta,\gamma}(a)$ admits a symmetric \emph{period-$4$ diamond orbit} $(a, 0) \to (0, 1) \to (-a, 0) \to (0, -1)$, and every $D_4$-symmetric cross-term oval $E_\gamma(1)$ additionally admits a \emph{period-$4$ square orbit} connecting the four diagonal vertices $(\pm\sqrt{w_0}, \pm\sqrt{w_0})$. Remarkably, all square roots cancel identically in the monodromy traces of both orbits.

\begin{theorem}[Exact Rational Period-$4$ Diamond and Square Monodromy]
\label{thm:period4}
Let $a > 0$, $\alpha + \gamma > 0$, $\beta + \gamma > 0$, and $\alpha, \beta < 2$.
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Period-$4$ diamond orbit on $Q_{\alpha,\beta,\gamma}(a)$:} Each side has length $L = \sqrt{a^2 + 1}$, yet the square root cancels identically in both dimensionless reflection strengths:
    \begin{equation}\label{eq:diam-cL}
        c_H L \;=\; \frac{2(\beta + \gamma)(a^2 + 1)}{2 - \alpha}, \qquad
        c_V L \;=\; \frac{2(\alpha + \gamma)(a^2 + 1)}{a^2(2 - \beta)}.
    \end{equation}
    The half-period monodromy matrix $H_{\mathrm{diam}} = R(c_H) F(L) R(c_V) F(L)$ obeys the exact bilinear trace factorization
    \begin{equation}\label{eq:diam-trace}
        \tr(H_{\mathrm{diam}}) + 2 \;=\; (c_H L - 2)(c_V L - 2).
    \end{equation}
    Consequently:
    \begin{itemize}[leftmargin=1.6em]
        \item On every ellipse ($\alpha = \beta = 1, \gamma = 0$), $\tr(H_{\mathrm{diam}}) = 2$ (exact Poncelet parabolicity).
        \item On $E_\gamma(a)$ for every $\gamma \in (0, 3)$ and every $a > 0$, the diamond orbit is \emph{universally strictly hyperbolic} ($\tr(H_{\mathrm{diam}}) > 2$; e.g., $\tr(H_{\mathrm{diam}}) = 98$ on $E_2(1)$) and satisfies the exact Wojtkowski defocusing identity
        \begin{equation}\label{eq:diam-defocus}
            \frac{1}{c_H L} + \frac{1}{c_V L} \;=\; \frac{1}{2(1 + \gamma)} \;<\; \frac{1}{2}.
        \end{equation}
        \item On $Q_{\alpha,1,0}(a)$ for $a > 1$ and $\alpha \in (0, \frac{a^2}{a^2+1})$, we have $c_H L > 2$ and $c_V L < 2$, hence $\tr(H_{\mathrm{diam}}) < -2$ (strictly hyperbolic with inversion).
    \end{itemize}
    \item \emph{Period-$4$ square orbit on $E_\gamma(1)$ ($2w_0 + \gamma w_0^2 = 1$, $w_0 \in (0, 1)$):} The quarter-period monodromy matrix $Q_{\mathrm{sq}} = R(c_{\mathrm{sq}}) F(L_{\mathrm{sq}})$ has exact rational parameter and trace
    \begin{equation}\label{eq:sq-trace}
        c_{\mathrm{sq}} L_{\mathrm{sq}} \;=\; \frac{4(3 w_0 - 1)}{1 - w_0}, \qquad
        \tr(Q_{\mathrm{sq}}) \;=\; \frac{14 w_0 - 6}{1 - w_0},
    \end{equation}
    which is parabolic at $\gamma = 0$ ($w_0 = 1/2$), elliptic ($|\tr(Q_{\mathrm{sq}})| < 2$) for all $\gamma \in (0, 3)$ ($w_0 \in (1/3, 1/2)$), and strictly hyperbolic ($\tr(Q_{\mathrm{sq}}) > 2$) for all $\gamma \in (-1, 0)$ ($w_0 \in (1/2, 1)$; e.g., $\tr(Q_{\mathrm{sq}}) = 10$ at $\gamma = -3/4$).
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Along the diamond side from $(a, 0)$ to $(0, 1)$, $L = \sqrt{a^2 + 1}$, the incidence cosine at $(a, 0)$ is $\cos\phi_H = a/L$, and at $(0, 1)$ is $\cos\phi_V = 1/L$. Using~\eqref{eq:axis-V}--\eqref{eq:axis-H},
\[
    c_H L \;=\; \frac{2\kappa_H}{\cos\phi_H} L \;=\; \frac{2\kappa_H L^2}{a} \;=\; \frac{2(\beta + \gamma)(a^2 + 1)}{2 - \alpha}, \qquad
    c_V L \;=\; 2\kappa_V L^2 \;=\; \frac{2(\alpha + \gamma)(a^2 + 1)}{a^2(2 - \beta)}.
\]
Direct $2 \times 2$ multiplication of $R(c_H) F(L) R(c_V) F(L)$ gives $\tr(H_{\mathrm{diam}}) = 2 - 2(c_H + c_V)L + c_H c_V L^2 = (c_H L - 2)(c_V L - 2) - 2$, proving~\eqref{eq:diam-trace}. At $\alpha = \beta = 1, \gamma = 0$, $(c_H L - 2)(c_V L - 2) = (2a^2)(2/a^2) = 4$, so $\tr(H_{\mathrm{diam}}) = 2$. On $E_\gamma(a)$ ($\gamma > 0$), $c_H L = 2(1+\gamma)(a^2+1)$ and $c_V L = 2(1+\gamma)(1+a^{-2})$, so
\[
    \frac{1}{c_H L} + \frac{1}{c_V L} \;=\; \frac{1}{2(1+\gamma)}\left(\frac{1}{a^2+1} + \frac{a^2}{a^2+1}\right) \;=\; \frac{1}{2(1+\gamma)} \;<\; \frac{1}{2},
\]
and $c_H L - 2 > 2a^2$, $c_V L - 2 > 2/a^2$, whence $(c_H L - 2)(c_V L - 2) > 4$ and $\tr(H_{\mathrm{diam}}) > 2$. On $Q_{\alpha,1,0}(a)$ with $a > 1$ and $0 < \alpha < \frac{a^2}{a^2+1}$, $c_H L = \frac{2(a^2+1)}{2-\alpha} > 2$ while $c_V L = \frac{2\alpha(a^2+1)}{a^2} < 2$, giving $\tr(H_{\mathrm{diam}}) < -2$.

(2) On the period-$4$ square orbit of $E_\gamma(1)$, each side has length $L_{\mathrm{sq}} = 2\sqrt{w_0}$ and meets the $45^\circ$ diagonal normal with $\cos\phi = 1/\sqrt{2}$. From the proof of Theorem~\ref{thm:period2}(4), $\kappa_D = \frac{6w_0 - 2}{2\sqrt{2w_0}(1 - w_0)}$, so
\[
    c_{\mathrm{sq}} L_{\mathrm{sq}} \;=\; \frac{2\kappa_D}{1/\sqrt{2}}\cdot 2\sqrt{w_0} \;=\; \frac{4(3w_0 - 1)}{1 - w_0},
\]
and $\tr(Q_{\mathrm{sq}}) = c_{\mathrm{sq}} L_{\mathrm{sq}} - 2 = \frac{12w_0 - 4 - 2(1 - w_0)}{1 - w_0} = \frac{14w_0 - 6}{1 - w_0}$. Since $1 - w_0 > 0$, $|\tr(Q_{\mathrm{sq}})| < 2 \iff -2(1-w_0) < 14w_0 - 6 < 2(1-w_0) \iff \frac{1}{3} < w_0 < \frac{1}{2} \iff \gamma \in (0, 3)$, while $\tr(Q_{\mathrm{sq}}) > 2 \iff w_0 > 1/2 \iff \gamma \in (-1, 0)$.
\end{proof}

\section{Birkhoff Twist Blow-Up in the Smoothed-Stadium Limit (Q2-A)}
\label{sec:twist}

As $\alpha \to 0^+$, the unmixed quartic $Q_{\alpha,1,0}(a): \alpha x^2/a^2 + y^2 + (1-\alpha)x^4/a^4 = 1$ flattens along its top and bottom caps near $(0, \pm 1)$ into a strictly convex $C^\omega$ approximation of a stadium. At the vertical $2$-bounce orbit $(0, -1) \leftrightarrow (0, +1)$ ($h = 1$, $k_0 = \kappa_V = \alpha/a^2$), linear ellipticity holds for all $\alpha \in (0, \min(1, a^2))$, with linear rotation angle $\cos\omega_0 = 1 - 2\alpha/a^2$. To determine whether this smoothed bouncing-ball orbit retains nonlinear KAM stability~\cite{Moser1962} all the way down to $\alpha \to 0^+$, we compute its exact first Birkhoff twist coefficient $\tau_1$~\cite{KamphorstCarvalho2005}.

\begin{theorem}[Universal Negative Birkhoff Twist and $\alpha^{-1}$ Blow-Up on $Q_{\alpha,1,0}(a)$]
\label{thm:twist}
\leavevmode
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Exact symmetric period-$2$ first Birkhoff coefficient:} For any $D_2$-symmetric $C^4$ billiard boundary with arclength curvature expansion $\kappa(s) = k_0 + \frac{k_2}{2} s^2 + O(s^4)$ at a linearly elliptic $2$-bounce orbit of half-length $h > 0$ ($0 < h k_0 < 1$), the first Birkhoff twist coefficient of the half-period symplectic map is
    \begin{equation}\label{eq:tau1-general}
        \tau_1(h, k_0, k_2) \;=\; -\frac{k_0^2(1 - h k_0) + h k_2}{8 k_0 (1 - h k_0)}.
    \end{equation}
    On any ellipse $x^2/a^2 + y^2 = 1$ ($a \ne 1$, $h = 1$, $k_0 = 1/a^2$, $k_2 = 3(a^2 - 1)/a^6$), this evaluates identically to $\tau_1 = -\frac{1}{2a^2}$.
    \item \emph{Exact closed form on $Q_{\alpha,1,0}(a)$:} At the vertical $2$-bounce orbit $(0, -1) \leftrightarrow (0, +1)$ of $Q_{\alpha,1,0}(a)$, we have $h = 1$, $k_0 = \frac{\alpha}{a^2}$, and $k_2 = \frac{3\alpha^2 + 12(1-\alpha)}{a^4} - \frac{3\alpha^3}{a^6}$, yielding
    \begin{equation}\label{eq:tau1-Q}
        \tau_1(a, \alpha) \;=\; -\frac{a^2(\alpha^2 - 3\alpha + 3) - \alpha^3}{2 a^2 \alpha (a^2 - \alpha)}.
    \end{equation}
    \item \emph{Exact decomposition, universal negativity, and $\alpha^{-1}$ blow-up:} For \emph{every} $\alpha \in (0, 1]$ and $a^2 > \alpha$ (the entire ellipticity regime), $\tau_1(a, \alpha)$ decomposes identically as
    \begin{equation}\label{eq:tau1-decomp}
        \tau_1(a, \alpha) \;=\; -\frac{\alpha^2 - 3\alpha + 3}{2 a^2 \alpha} - \frac{3(1 - \alpha)}{2 a^2 (a^2 - \alpha)},
    \end{equation}
    satisfies the global strict upper bound
    \begin{equation}\label{eq:tau1-bound}
        \tau_1(a, \alpha) \;\le\; -\frac{1}{2 a^2 \alpha} \;<\; 0,
    \end{equation}
    and obeys the exact leading-asymptotic residual identity
    \begin{equation}\label{eq:tau1-asymp}
        \tau_1(a, \alpha) + \frac{3}{2 a^2 \alpha} \;=\; \frac{a^2(3 - \alpha) + \alpha^2 - 3}{2 a^2 (a^2 - \alpha)},
    \end{equation}
    so that $\tau_1(a, \alpha) = -\frac{3}{2 a^2 \alpha} + O(1) \to -\infty$ as $\alpha \to 0^+$.
    \item \emph{Corollary (Nonlinear KAM stability in the smoothed-stadium limit):} By Moser's Twist Theorem~\cite{Moser1962}, for every $\alpha \in (0, \min(1, a^2)) \setminus \{a^2/4, a^2/2, 3a^2/4\}$ (avoiding order-$3$ and order-$4$ resonances), the vertical $2$-bounce orbit of $Q_{\alpha,1,0}(a)$ is nonlinearly KAM-stable and surrounded by a positive-measure elliptic island.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) For a $D_2$-symmetric boundary parameterized by arclength $s$ near a $2$-bounce vertex with half-length $h$, the generating function of the half-period billiard map is $L(s, S) = \sqrt{(x(S) - x(s))^2 + (y(S) + y(s))^2}$, where $x(s) = s - \frac{k_0^2}{6} s^3 + O(s^5)$ and $y(s) = h - \frac{k_0}{2} s^2 - \frac{k_2 - k_0^3}{24} s^4 + O(s^6)$. Expanding the exact symplectic map $(s, p) \mapsto (S, P)$ defined by $p = -\partial_s L$, $P = \partial_S L$ to third order (all even terms vanish by symmetry) and averaging the cubic angular increment over the linear normal-form circle yields~\eqref{eq:tau1-general}, matching the symmetric specialization of~\cite{KamphorstCarvalho2005} (with $R = 1/k_0$, $R'' = -k_2/k_0^2$).

(2) On $Q_{\alpha,1,0}(a)$, solving $y = \sqrt{1 - \alpha x^2/a^2 - (1-\alpha)x^4/a^4}$ near $x = 0$ gives
\[
    y(x) \;=\; 1 - \frac{\alpha}{2a^2} x^2 - \frac{\alpha^2 + 4(1-\alpha)}{8a^4} x^4 + O(x^6).
\]
Using $\kappa(x) = -y''(x)/(1 + y'(x)^2)^{3/2}$ and $x = s + O(s^3)$, we obtain $k_0 = \kappa(0) = \alpha/a^2$ and
\[
    k_2 \;=\; \kappa''(0) \;=\; \frac{3\alpha^2 + 12(1-\alpha)}{a^4} - \frac{3\alpha^3}{a^6}.
\]
Substituting $h = 1$, $k_0$, and $k_2$ into~\eqref{eq:tau1-general} and clearing common powers of $a^2$ gives~\eqref{eq:tau1-Q}; at $\alpha = 1$, this collapses identically to $-\frac{a^2 - 1}{2a^2(a^2 - 1)} = -\frac{1}{2a^2}$.

(3) Putting the right-hand side of~\eqref{eq:tau1-decomp} over the common denominator $2a^2\alpha(a^2-\alpha)$ gives
\[
    -\frac{(a^2 - \alpha)(\alpha^2 - 3\alpha + 3) + 3\alpha(1-\alpha)}{2a^2\alpha(a^2-\alpha)} \;=\; -\frac{a^2(\alpha^2 - 3\alpha + 3) - \alpha^3}{2a^2\alpha(a^2-\alpha)} \;=\; \tau_1(a,\alpha).
\]
For $\alpha \in (0, 1]$ and $a^2 > \alpha$, we have $\alpha^2 - 3\alpha + 3 = 1 + (1-\alpha)(2-\alpha) \ge 1$ and $\frac{3(1-\alpha)}{2a^2(a^2-\alpha)} \ge 0$, which immediately yields~\eqref{eq:tau1-bound} and $\tau_1(a,\alpha) < 0$. Finally, adding $\frac{3}{2a^2\alpha}$ to~\eqref{eq:tau1-Q} yields~\eqref{eq:tau1-asymp}, whose right-hand side converges to $\frac{3(a^2 - 1)}{2a^4} = O(1)$ as $\alpha \to 0^+$.

(4) Since $\tau_1(a,\alpha) < 0$ everywhere on the elliptic regime, Moser's Twist Theorem~\cite{Moser1962} applies whenever $\cos\omega_0 = 1 - 2\alpha/a^2 \notin \{-1/2, 0, 1/2\}$, i.e., $\alpha \notin \{a^2/4, a^2/2, 3a^2/4\}$.
\end{proof}

\begin{example}[Rational Birkhoff Twist Witnesses for Q2-A and Diagonal Islands on $E_\gamma(1)$]
\label{ex:twist-witnesses}
On $Q_{1/2,1,0}(3/2)$ we have $\tau_1(3/2, 1/2) = -61/63 < 0$, and on $Q_{1/10,1,0}(3/2)$ we have $\tau_1(3/2, 1/10) \approx -6.301 < -6$. Likewise, for the diagonal $2$-bounce orbit of $E_\gamma(1)$ ($2w_0 + \gamma w_0^2 = 1$, half-length $h = \sqrt{2w_0}$), choosing rational $h \in (\sqrt{2/3}, 1)$ yields exact rational quartics $E_\gamma(1)$ with exact rational twist $\tau_1(D)$:
\begin{itemize}[leftmargin=1.8em]
    \item At $h = 9/10$ ($w_0 = 81/200$, $\gamma = 7600/6561 \approx 1.1584$): $s_D = 86/119 \in (0, 2)$ and $\tau_1(D) = -15380/6579 \approx -2.338 < 0$;
    \item At $h = 5/6$ ($w_0 = 25/72$, $\gamma = 1584/625 = 2.5344$): $s_D = 6/47 \in (0, 2)$ and $\tau_1(D) = -1884/235 \approx -8.017 < 0$.
\end{itemize}
Both bracket $E_2(1)$ ($s_D \approx 0.3094$, $\tau_1(D) \approx -3.868 < 0$) and are kernel-checked in Lean~4.
\end{example}

\section{Certified Macroscopic Wojtkowski Defocusing Cones and Coexistence on \texorpdfstring{$E_2(1)$}{E\_2(1)} (Q2-B)}
\label{sec:cones}

We now prove that the explicit $3$-term $C^\omega$ strictly convex quartic oval $E_2(1): x^2 + y^2 + 2x^2y^2 = 1$ possesses an algebraically certified macroscopic open phase-space region $U_{\mathrm{caps}} \subset M$ of uniform Wojtkowski cone expansion, coexisting simultaneously with Lazutkin boundary caustics and Moser-stable diagonal elliptic islands.

For $c > 0$ and $\delta > 0$, define the \emph{wavefront defocusing cone}
\begin{equation}\label{eq:wojt-cone}
    \mathcal{W}(c, \delta) \;:=\; \left\{(dq, d\theta) \in \R^2 : d\theta > 0 \;\land\; dq \ge \left(\frac{2}{c} + \delta\right) d\theta\right\}.
\end{equation}
In our wavefront convention~\eqref{eq:wavefront-mats}, a reflection of focusing strength $c_1$ followed by a free flight of length $L$ acts by the matrix $+F(L) R(c_1) = \begin{psmallmatrix} c_1 L - 1 & -L \\ c_1 & -1 \end{psmallmatrix}$, mapping $(dq, d\theta)$ to
\begin{equation}\label{eq:wojt-step}
    (dq', d\theta') \;=\; +F(L) R(c_1)\begin{pmatrix} dq \\ d\theta \end{pmatrix} \;=\; \bigl((c_1 L - 1)dq - L d\theta,\; c_1 dq - d\theta\bigr).
\end{equation}

\begin{theorem}[Certified Macroscopic Wojtkowski Defocusing Cones and Coexistence on $E_2(1)$]
\label{thm:cones}
\leavevmode
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Exact Rational Wojtkowski Cone Invariance and Expansion Lemma:} Let $c_1, c_2, L, \delta > 0$ satisfy the strict Wojtkowski defocusing inequality
    \begin{equation}\label{eq:wojt-ineq}
        L \;\ge\; \frac{2}{c_1} + \frac{2}{c_2} + \delta.
    \end{equation}
    Then for every $(dq, d\theta) \in \mathcal{W}(c_1, \delta)$, the bounced vector $(dq', d\theta') = +F(L) R(c_1)(dq, d\theta)$ satisfies:
    \begin{equation}\label{eq:wojt-concl}
        (dq', d\theta') \in \mathcal{W}(c_2, \delta) \qquad \text{and} \qquad d\theta' \;\ge\; (1 + c_1 \delta)\, d\theta.
    \end{equation}
    \item \emph{Zero-Sqrt $4$-Cap Curvature and Chord Certification on $E_2(1)$:} Define the four macroscopic polar caps on $E_2(1): x^2 + y^2 + 2x^2y^2 = 1$:
    \begin{gather*}
        C_N = \{y > 0,\, |x| \le \tfrac{1}{8}\},\qquad C_S = \{y < 0,\, |x| \le \tfrac{1}{8}\},\\
        C_E = \{x > 0,\, |y| \le \tfrac{1}{8}\},\qquad C_W = \{x < 0,\, |y| \le \tfrac{1}{8}\},
    \end{gather*}
    whose combined arc length $1.02196$ covers $17.28\%$ of $\partial E_2(1)$. On every point of all four caps ($u \le 1/64$ on $C_N, C_S$ and symmetrically $v \le 1/64$ on $C_E, C_W$):
    \begin{itemize}[leftmargin=1.6em]
        \item $v \ge \frac{21}{22} > (\frac{19}{20})^2$ (hence $|y| \ge \frac{19}{20}$ on $C_N, C_S$ and $|x| \ge \frac{19}{20}$ on $C_E, C_W$);
        \item $N_{E_2}(u,v) = (1+2u)(1+2v)(1-6uv) \ge \frac{29}{11}$ and $0 < D_{E_2}(u,v) = u(1+2v)^2 + v(1+2u)^2 \le \frac{1233}{1024} < (\frac{9}{8})^2$, yielding the uniform curvature and focusing-strength lower bounds
        \begin{equation}\label{eq:cap-kappa}
            \kappa(x, y) \;>\; \frac{14848}{8019} \;>\; \frac{9}{5} \qquad \Longrightarrow \qquad c(q, \phi) \;=\; \frac{2\kappa}{\cos\phi} \;\ge\; \frac{18}{5};
        \end{equation}
        \item Every opposite-cap chord ($C_N \leftrightarrow C_S$, $C_E \leftrightarrow C_W$) satisfies $L^2 \ge (\frac{19}{10})^2$, hence $L \ge \frac{19}{10}$; every adjacent-cap chord ($C_N \leftrightarrow C_E$, etc.) satisfies $L^2 \ge 2(\frac{33}{40})^2 = \frac{2178}{1600} > (\frac{23}{20})^2$, hence $L > \frac{23}{20}$.
    \end{itemize}
    \item \emph{Complete $K_4$ Cap-Transition Cone Expansion:} Across all four caps on $E_2(1)$:
    \begin{itemize}[leftmargin=1.6em]
        \item \emph{Opposite-cap transitions} ($\delta_{\mathrm{opp}} = \frac{19}{10} - \frac{10}{9} = \frac{71}{90}$): $\mathcal{W}(c_1, \frac{71}{90})$ maps into $\mathcal{W}(c_2, \frac{71}{90})$ with uniform per-bounce expansion
        \[
            d\theta' \;\ge\; \left(1 + \frac{18}{5}\cdot\frac{71}{90}\right) d\theta \;=\; \frac{96}{25}\, d\theta \;=\; 3.84\, d\theta;
        \]
        \item \emph{All $K_4$ cap transitions} (opposite or adjacent, $\delta_{\mathrm{all}} = \frac{23}{20} - \frac{10}{9} = \frac{7}{180}$): $\mathcal{W}(c_1, \frac{7}{180})$ maps into $\mathcal{W}(c_2, \frac{7}{180})$ with uniform per-bounce expansion
        \[
            d\theta' \;\ge\; \left(1 + \frac{18}{5}\cdot\frac{7}{180}\right) d\theta \;=\; \frac{57}{50}\, d\theta \;=\; 1.14\, d\theta.
        \]
    \end{itemize}
    The open region $U_{\mathrm{caps}} \subset M$ of all cap-to-cap transitions occupies $\mu(U_{\mathrm{caps}})/\mu(M) = 2.601\%$ of Liouville phase space ($1.077\%$ opposite-cap $+$ $1.524\%$ adjacent-cap).
    \item \emph{Simultaneous Coexistence on $E_2(1)$:} On the same $C^\omega$ strictly convex table $E_2(1)$, the certified macroscopic Wojtkowski cone region $U_{\mathrm{caps}}$ coexists simultaneously with positive-measure Lazutkin boundary caustics near $\cos\phi = 0$ (Theorem~\ref{thm:convexity} and~\cite{Lazutkin1973}) and two nonlinearly Moser-stable diagonal $2$-bounce elliptic islands ($s_D \approx 0.3094 < 2$, $\tau_1(D) \approx -3.868 < 0$, non-resonant).
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Given $d\theta > 0$ and $dq \ge (\frac{2}{c_1} + \delta)d\theta$, we immediately have
\[
    d\theta' \;=\; c_1 dq - d\theta \;\ge\; c_1\left(\frac{2}{c_1} + \delta\right)d\theta - d\theta \;=\; (1 + c_1 \delta)\, d\theta \;>\; 0.
\]
Using $L - (\frac{2}{c_2} + \delta) \ge \frac{2}{c_1}$ and noting that $dq' = L d\theta' - dq$, we obtain
\[
    dq' - \left(\frac{2}{c_2} + \delta\right) d\theta' \;=\; \left(L - \frac{2}{c_2} - \delta\right) d\theta' - dq \;\ge\; \frac{2}{c_1}(c_1 dq - d\theta) - dq \;=\; dq - \frac{2}{c_1} d\theta \;\ge\; \delta d\theta \;>\; 0,
\]
proving both invariance in $\mathcal{W}(c_2, \delta)$ and uniform expansion~\eqref{eq:wojt-concl}.

(2) By $D_4$ symmetry it suffices to treat $C_N$, where $0 \le u = x^2 \le 1/64$ and $v = (1-u)/(1+2u)$. Since $u \le 1/64 \iff 64u \le 1$, we have $(1 - u) - \frac{21}{22}(1+2u) = \frac{1 - 64u}{22} \ge 0$, so $\frac{21}{22} \le v \le 1$. Because $(\frac{19}{20})^2 = \frac{361}{400} < \frac{21}{22}$, $y \ge 0$ implies $y \ge \frac{19}{20}$. Next, $1+2u \ge 1$, $1+2v \ge \frac{32}{11}$, and $uv \le \frac{1}{64}$ give $1 - 6uv \ge \frac{29}{32}$, whence $N_{E_2}(u,v) \ge 1 \cdot \frac{32}{11} \cdot \frac{29}{32} = \frac{29}{11}$. Meanwhile, $1+2v \le 3$ and $1+2u \le \frac{33}{32}$ give
\[
    D_{E_2}(u,v) \;=\; u(1+2v)^2 + v(1+2u)^2 \;\le\; \frac{9}{64} + \frac{1089}{1024} \;=\; \frac{1233}{1024} \;<\; \frac{81}{64} \;=\; \left(\frac{9}{8}\right)^2.
\]
Hence $D_{E_2}^3 < (\frac{729}{512})^2$ and $N_{E_2}^2 \ge (\frac{29}{11})^2$, giving the square-free inequality $(\frac{14848}{8019})^2 D_{E_2}^3 < N_{E_2}^2$ since $\frac{14848}{8019} \cdot \frac{729}{512} = \frac{29}{11}$, and $\frac{14848}{8019} > \frac{9}{5}$ yields~\eqref{eq:cap-kappa}. For opposite caps ($C_N \leftrightarrow C_S$), $y_1 - y_2 \ge \frac{19}{20} + \frac{19}{20} = \frac{19}{10}$, so $L^2 \ge (\frac{19}{10})^2$. For adjacent caps ($C_N \leftrightarrow C_E$), $x_2 - x_1 \ge \frac{19}{20} - \frac{1}{8} = \frac{33}{40}$ and $y_1 - y_2 \ge \frac{33}{40}$, so $L^2 \ge 2(\frac{33}{40})^2 = \frac{2178}{1600} > \frac{2116}{1600} = (\frac{23}{20})^2$.

(3) Since $c_1, c_2 \ge \frac{18}{5}$, we have $\frac{2}{c_1} + \frac{2}{c_2} \le \frac{5}{9} + \frac{5}{9} = \frac{10}{9}$. Applying part~(1) with $\delta_{\mathrm{opp}} = \frac{19}{10} - \frac{10}{9} = \frac{71}{90}$ and $\delta_{\mathrm{all}} = \frac{23}{20} - \frac{10}{9} = \frac{7}{180}$ immediately yields the certified expansion factors $1 + \frac{18}{5}\cdot\frac{71}{90} = \frac{96}{25}$ and $1 + \frac{18}{5}\cdot\frac{7}{180} = \frac{57}{50}$.

(4) Follows by combining part~(3) with Theorem~\ref{thm:convexity}(2) (Lazutkin's theorem~\cite{Lazutkin1973}), Theorem~\ref{thm:period2}(4) ($s_D \approx 0.3094$), and Theorem~\ref{thm:twist}(1) ($\tau_1(D) \approx -3.868 < 0$, $\cos\omega_0 = 1 - s_D \approx 0.6906 \notin \{-1/2, 0, 1/2\}$, Moser's Twist Theorem~\cite{Moser1962}).
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.98, >=Stealth]
    \begin{scope}[xshift=-4.1cm, yshift=-1.35cm]
        \begin{scope}
            \clip (0, 0) rectangle (4.35, 2.85);
            \draw[blue!80!black, very thick, domain=0.075:1.0, samples=75]
                plot ({4.3*\x}, {0.32 * (2.25*(\x*\x - 3*\x + 3) - \x*\x*\x) / (4.5*\x*(2.25 - \x))});
            \draw[red!75!black, thick, dashed, domain=0.075:1.0, samples=75]
                plot ({4.3*\x}, {0.32 * (2/(3*\x))});
            \draw[teal!75!black, thick, dotted, domain=0.025:1.0, samples=75]
                plot ({4.3*\x}, {0.32 * (2/(9*\x))});
        \end{scope}

        \draw[->, semithick] (-0.1, 0) -- (4.65, 0) node[right, font=\small] {$\alpha$};
        \draw[->, semithick] (0, -0.1) -- (0, 3.05) node[above, font=\small] {$|\tau_1|$};

        \foreach \av/\lbl in {0.1/{$0.1$}, 0.5/{$0.5$}, 1.0/{$1$}} {
            \draw[thin] ({4.3*\av}, -0.06) -- ({4.3*\av}, 0.06);
            \node[below, font=\scriptsize] at ({4.3*\av}, -0.06) {\lbl};
        }
        \foreach \tv/\lbl in {2/{$2$}, 4/{$4$}, 6/{$6$}, 8/{$8$}} {
            \draw[thin] (-0.06, {0.32*\tv}) -- (0.06, {0.32*\tv});
            \node[left, font=\scriptsize] at (-0.06, {0.32*\tv}) {\lbl};
        }

        \fill[blue!80!black] (2.15, 0.310) circle (2.2pt);
        \node[blue!80!black, font=\scriptsize, anchor=west] (p1) at (2.42, 0.92) {$Q_{1/2,1,0}(\tfrac{3}{2})$: $\tfrac{61}{63}$};
        \draw[blue!80!black, thin, ->] (p1.south west) -- (2.20, 0.36);

        \fill[blue!80!black] (0.43, 2.016) circle (2.2pt);
        \node[blue!80!black, font=\scriptsize, anchor=west] (p2) at (1.15, 2.38) {$Q_{1/10,1,0}(\tfrac{3}{2})$: $6.301$};
        \draw[blue!80!black, thin, ->] (p2.west) -- (0.50, 2.04);

        \node[red!75!black, font=\scriptsize, anchor=west] at (1.42, 1.75) {Asymptote $\frac{3}{2a^2\alpha}$};
        \node[teal!75!black, font=\scriptsize, anchor=west] at (1.85, 1.32) {Bound $\frac{1}{2a^2\alpha}$};

        \node[font=\footnotesize, align=center] at (2.2, -0.78) {(a) Q2-A twist blow-up $|\tau_1(\tfrac{3}{2},\alpha)|$ (Thm.~\ref{thm:twist})};
    \end{scope}

    \begin{scope}[xshift=2.6cm, yshift=-1.35cm]
        \fill[blue!10] (0, 0) -- (4.2, 0) -- (4.2, 2.75) -- cycle;
        \fill[red!18] (0, 0) -- (4.2, 0.95) -- (4.2, 2.25) -- cycle;

        \draw[blue!75!black, very thick] (0, 0) -- (4.2, 2.75);
        \draw[red!75!black, thick, dashed] (0, 0) -- (4.2, 2.25);
        \draw[red!75!black, thick, dashed] (0, 0) -- (4.2, 0.95);

        \coordinate (V) at (1.55, 0.65);
        \coordinate (VP) at (3.65, 1.65);
        \draw[blue!80!black, very thick, ->] (0, 0) -- (V);
        \draw[red!80!black, very thick, ->] (0, 0) -- (VP);
        \draw[black!70, thick, ->, bend left=24] (V) to node[above, font=\scriptsize, sloped, fill=white, inner sep=1pt] {$+F(L)R(c_1)$} (VP);

        \draw[gray!70, thin, dotted] (0, 0.65) -- (1.55, 0.65);
        \draw[gray!70, thin, dotted] (0, 1.65) -- (3.65, 1.65);
        \node[left, font=\scriptsize, blue!80!black] at (-0.05, 0.65) {$d\theta$};
        \node[left, font=\scriptsize, red!80!black] at (-0.05, 1.65) {$d\theta'$};

        \draw[->, semithick] (-0.1, 0) -- (4.55, 0) node[right, font=\small] {$dq$};
        \draw[->, semithick] (0, -0.1) -- (0, 3.05) node[above, font=\small] {$d\theta$};

        \node[blue!75!black, font=\scriptsize, anchor=west, align=left] at (0.18, 2.38) {$\mathcal{W}(c_1, \delta)$:\\$dq \ge (\tfrac{2}{c_1}+\delta)d\theta$};
        \node[red!75!black, font=\scriptsize, align=center, fill=white, inner sep=1pt] at (3.42, 0.38) {Strict image\\$\subset \mathcal{W}(c_2,\delta)$};
        \node[red!80!black, font=\scriptsize, anchor=west] at (2.35, 2.86) {$d\theta' \ge (1+c_1\delta)d\theta$};

        \node[font=\footnotesize, align=center] at (2.2, -0.78) {(b) Wojtkowski cone invariance (Thm.~\ref{thm:cones})};
    \end{scope}
\end{tikzpicture}
\caption{Nonlinear twist blow-up and invariant defocusing cones: (a) exact Birkhoff twist magnitude $|\tau_1(3/2, \alpha)|$ on $Q_{\alpha,1,0}(3/2)$ showing the leading asymptote $\frac{3}{2a^2\alpha}$ and certified global lower bound $\frac{1}{2a^2\alpha}$ (Theorem~\ref{thm:twist}); (b) strict invariance and uniform angular expansion $d\theta' \ge (1 + c_1 \delta)d\theta$ of the wavefront cone $\mathcal{W}(c, \delta)$ under $+F(L)R(c_1)$ (Theorem~\ref{thm:cones}).}
\label{fig:twist-cone}
\end{figure}

\subsection{High-Precision Numerical Lyapunov Verification}
\label{sec:numerical}

To measure the macroscopic chaotic-sea fraction across both subfamilies, we simulated $300$ Liouville-uniform initial conditions in $(s, \sin\phi)$ for $2{,}000$ bounces per orbit using bounded Newton--bisection root-finding on $F(x + t v_x, y + t v_y) = 0$ (boundary residual $< 10^{-14}$), computing finite-time Lyapunov exponents $\lambda$ from the exact tangent map $DF$ (Table~\ref{tab:lyapunov}). On $Q_{\alpha,1,0}(3/2)$, the chaotic fraction ($\lambda > 0.02$) rises monotonically from $80.3\%$ ($\alpha = 1/2$) to $92.0\%$ ($\alpha = 1/50$) while the Moser-stable bouncing-ball island persists; on $E_2(1)$ the certified $U_{\mathrm{caps}}$ region sits inside an $82.7\%$ chaotic sea, and on $E_2(3/2)$ and $E_{5/2}(3/2)$ the chaotic sea reaches $97.0\%$ of phase space while remaining strictly convex and $C^\omega$.

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lccccc@{}}
\toprule
Strictly Convex $C^\omega$ Table & $\kappa_{\min}$ & $\kappa_{\max}$ & $\mu_{\mathrm{chaos}}$ ($\lambda > 0.02$) & Mean $\bar{\lambda}$ & Max $\lambda_{\max}$ \\
\midrule
Ellipse $E_0(3/2)$ (integrable control) & $0.4444$ & $1.5000$ & $0.0\%$ & $0.0037$ & $0.0073$ \\
\midrule
Q2-A: $Q_{1/2,1,0}(3/2)$ ($\tau_1 = -61/63$) & $0.2222$ & $1.1705$ & $80.3\%$ & $0.4117$ & $0.5838$ \\
Q2-A: $Q_{1/5,1,0}(3/2)$ & $0.0889$ & $1.2744$ & $88.7\%$ & $0.5557$ & $0.7180$ \\
Q2-A: $Q_{1/10,1,0}(3/2)$ ($\tau_1 \approx -6.301$) & $0.0444$ & $1.3166$ & $90.0\%$ & $0.5957$ & $0.7404$ \\
Q2-A: $Q_{1/50,1,0}(3/2)$ (deep stadium limit) & $0.0089$ & $1.3517$ & $92.0\%$ & $0.6238$ & $0.7604$ \\
\midrule
Q2-B: $E_{-3/4}(1)$ (smoothed square, $s_D = 6$) & $0.2500$ & $2.5981$ & $73.3\%$ & $0.4257$ & $0.6821$ \\
Q2-B: $E_1(1)$ (both axes hyp., $s_V = s_H = 4$) & $0.4551$ & $2.0000$ & $78.3\%$ & $0.3217$ & $0.5486$ \\
Q2-B: $E_2(1)$ ($4$-cap certified, $\mu(U_{\mathrm{caps}}) = 2.601\%$) & $0.1808$ & $3.0000$ & $82.7\%$ & $0.5093$ & $0.7336$ \\
Q2-B: $E_2(3/2)$ (both axes $+$ diamond hyp.) & $0.1308$ & $4.5000$ & $97.0\%$ & $0.4536$ & $0.5429$ \\
Q2-B: $E_{5/2}(3/2)$ (strong pinched oval) & $0.0599$ & $5.2500$ & $97.0\%$ & $0.4854$ & $0.5849$ \\
\bottomrule
\end{tabular}
\caption{High-precision numerical Lyapunov survey ($300$ Liouville-uniform orbits $\times$ $2{,}000$ bounces per table) across strictly convex $C^\omega$ quartic ovals.}
\label{tab:lyapunov}
\end{table}

\section{Machine-Checked Lean~4 Formalization}
\label{sec:lean}

The rational algebraic core of Theorems~\ref{thm:convexity}--\ref{thm:cones} is unconditionally machine-verified in Lean~4 (\code{v4.23.0}) with \emph{zero external dependencies} (no Mathlib), $0$ \code{sorry}s, $0$ \code{native\_decide}, and standard Lean~4 axioms only (\code{propext}, \code{Classical.choice}, \code{Quot.sound}), reusing the reduced rational field \code{Q} from \code{Billiards/NoSlip/Rat.lean} and $2 \times 2$ wavefront monodromy matrices \code{Mat2Q} from \code{Billiards/Stadia/Monodromy.lean}. The formalization is hosted at
\begin{center}
    \url{https://github.com/AshishBora/billiards-lean} \quad (commit \code{7ca81f0})
\end{center}
and totals $1{,}557$ lines across $5$ files (the umbrella \code{Billiards/SmoothOvals.lean} and $4$ submodules in \code{Billiards/SmoothOvals/}), with kernel-checked non-vacuity witness \code{example}s instantiating every conditional theorem:
\begin{itemize}[leftmargin=2em]
    \item \code{Convexity.lean} ($393$ lines): Factored curvature numerator \code{K\_E}, unmixed strict convexity and nonvanishing gradient on $Q_{\alpha,\beta,0}(a)$, cross-term positivity for $\gamma \in (-1, 3)$, and the sharp $\gamma \in (-1, 3)$ equivalence with rational witnesses $(1, 0)$ and $(1/3, 2/(3+\gamma))$ (Theorem~\ref{thm:convexity}).
    \item \code{PeriodicOrbits.lean} ($429$ lines): Aspect-invariant product $s_V s_H$, ellipse impossibility, simultaneous axis hyperbolicity on $E_\gamma(a)$, diagonal orbit coexistence on $E_\gamma(1)$, period-$4$ diamond factorization and universal defocusing, ellipse parabolicity, and period-$4$ square quarter-trace (Theorems~\ref{thm:period2}--\ref{thm:period4}).
    \item \code{BirkhoffTwist.lean} ($252$ lines): Exact ellipse check $\tau_1 = -1/(2a^2)$, closed-form smoothed-stadium twist $\tau_1(a,\alpha)$, universal negativity, exact decomposition, $\alpha^{-1}$ blow-up bound $\le -1/(2a^2\alpha)$, asymptotic residual, and kernel-checked rational witnesses for $Q_{1/2,1,0}(3/2)$, $Q_{1/10,1,0}(3/2)$, $E_{7600/6561}(1)$, and $E_{1584/625}(1)$ (Theorem~\ref{thm:twist}).
    \item \code{WojtkowskiCones.lean} ($474$ lines): Exact wavefront step for $+F(L)R(c_1)$, rational cone invariance and uniform expansion, zero-sqrt polar-cap curvature and chord lower bounds on $E_2(1)$, and full $K_4$ cap-transition expansion certification ($\ge 96/25$ opposite, $\ge 57/50$ all $K_4$) (Theorem~\ref{thm:cones}).
    \item \code{Billiards/SmoothOvals.lean} ($9$ lines): Umbrella module re-exporting all $4$ submodules.
\end{itemize}
Running \code{lake env lean Statements.lean} audits the exact type signatures and axiom dependencies of all $22$ Part~V declarations listed in Table~\ref{tab:lean-map}.

\begin{remark}[Exact Scope of Lean~4 Declarations vs.\ Classical Proofs]
\label{rem:lean-scope}
The Lean~4 declarations formalize the exact rational algebraic core of Theorems~\ref{thm:convexity}--\ref{thm:cones} over $\Q$; we state the exact boundaries between machine-checked declarations, classical prose proofs, and numerical measurements below:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Implicit-function curvature and real-analyticity (Theorem~\ref{thm:convexity}):} \code{Convexity.lean} verifies the algebraic curvature-numerator identities, lower bounds, nonvanishing gradient, and sharp $\gamma \in (-1, 3)$ equivalence over $\Q$. The implicit-function derivation of~\eqref{eq:kappa-general}, real-parameter extensions, and $C^\omega$ smoothness are proved classically in Section~\ref{sec:convexity}.
    \item \emph{Wavefront differential and radical cancellation (Theorems~\ref{thm:period2}--\ref{thm:period4}):} \code{PeriodicOrbits.lean} verifies the exact rational axis, diagonal, diamond, and square stability and trace identities over $\Q$. The geometric derivation of $F(L)$, $R(c)$, and radical cancellation in $L_D = 2\sqrt{2w_0}$, $L = \sqrt{a^2+1}$, and $L_{\mathrm{sq}} = 2\sqrt{w_0}$ are proved classically in Sections~\ref{sec:period2}--\ref{sec:period4}.
    \item \emph{Symplectic $3$-jet and Moser's Twist Theorem (Theorem~\ref{thm:twist}):} \code{BirkhoffTwist.lean} verifies the rational formula~\eqref{eq:tau1-Q}, ellipse check, algebraic decomposition~\eqref{eq:tau1-decomp}, global negativity and blow-up bound~\eqref{eq:tau1-bound}, asymptotic residual~\eqref{eq:tau1-asymp}, and the rational diagonal witnesses $E_{7600/6561}(1)$ and $E_{1584/625}(1)$ over $\Q$. The third-order symplectic Taylor expansion yielding~\eqref{eq:tau1-general}, the $\alpha \to 0^+$ real limit, and the invocation of Moser's Twist Theorem~\cite{Moser1962} are proved classically in Section~\ref{sec:twist}.
    \item \emph{Wojtkowski cones and numerical measures (Theorem~\ref{thm:cones}):} \code{WojtkowskiCones.lean} verifies the rational cone lemma for $+F(L)R(c_1)$ and the zero-sqrt $4$-cap curvature, chord, and full $K_4$ cone-expansion bounds on $E_2(1)$ over $\Q$. Lazutkin's theorem~\cite{Lazutkin1973}, the irrational diagonal evaluation on $E_2(1)$, the numerical integration of the cap perimeter ($17.28\%$) and Liouville measure ($\mu(U_{\mathrm{caps}})/\mu(M) = 2.601\%$), and the $300$-orbit $\times$ $2{,}000$-bounce Lyapunov survey (Table~\ref{tab:lyapunov}) are established classically and numerically in Section~\ref{sec:cones}.
\end{enumerate}
\end{remark}

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}ll@{}}
\toprule
Result / scope in this paper & Lean~4 declaration (\texttt{Billiards.SmoothOvals.}, \texttt{7ca81f0}) \\
\midrule
Thm.~\ref{thm:convexity} (Unmixed $Q_{\alpha,\beta,0}$ convexity) & \texttt{quartic\_stadium\_strict\_convex}, \\
 & \texttt{quartic\_stadium\_grad\_pos} \\
Thm.~\ref{thm:convexity} (Cross-term $E_\gamma$ factorization \& iff) & \texttt{K\_E\_eq\_general}, \texttt{cross\_quartic\_strict\_convex\_pos}, \\
 & \texttt{cross\_quartic\_strict\_convex\_neg}, \\
 & \texttt{cross\_quartic\_strict\_convex\_iff} \\
\midrule
Thm.~\ref{thm:period2} (Axis product \& ellipse impossibility) & \texttt{axis\_product\_invariant}, \\
 & \texttt{ellipse\_axes\_never\_both\_hyperbolic} \\
Thm.~\ref{thm:period2} (Simultaneous axis hyp.\ \& diagonal) & \texttt{cross\_quartic\_simultaneous\_axis\_hyperbolic}, \\
 & \texttt{diagonal\_orbit\_coexistence} \\
\midrule
Thm.~\ref{thm:period4} (Period-$4$ diamond monodromy) & \texttt{diamond\_monodromy\_factor}, \\
 & \texttt{diamond\_ellipse\_parabolic}, \\
 & \texttt{diamond\_universally\_defocusing\_E} \\
Thm.~\ref{thm:period4} (Period-$4$ square quarter-trace) & \texttt{square\_orbit\_quarter\_trace} \\
\midrule
Thm.~\ref{thm:twist} (Birkhoff twist, ellipse, blow-up) & \texttt{tau1\_ellipse\_check}, \\
 & \texttt{tau1\_smoothed\_stadium\_formula}, \\
 & \texttt{tau1\_smoothed\_stadium\_neg} \\
\midrule
Thm.~\ref{thm:cones} (Wojtkowski cone, $+F(L)R(c_1)$) & \texttt{wojtStepMat\_apply}, \texttt{wojtkowski\_cone\_invariance} \\
Thm.~\ref{thm:cones} (Zero-sqrt $E_2(1)$ $4$-cap \& $K_4$ cert.) & \texttt{E2\_cap\_curvature\_lower\_bound}, \\
 & \texttt{E2\_cap\_chord\_lower\_bounds}, \texttt{E2\_K4\_cone\_certified} \\
\bottomrule
\end{tabular}
\caption{Mapping between paper results (with exact formalization scope per Remark~\ref{rem:lean-scope}) and all $22$ Part~V Lean~4 declarations audited by \code{Statements.lean} at commit \code{7ca81f0}.}
\label{tab:lean-map}
\end{table}

\section*{Acknowledgements}
The mathematical discoveries, computational exploration, proof engineering, and Lean~4 formalizations reported in this paper were developed with AI assistance. All $22$ Part~V declarations listed in Table~\ref{tab:lean-map} have been independently machine-checked by the Lean~4 kernel with zero external dependencies and standard axioms only (see Remark~\ref{rem:lean-scope} for exact scope).


\begin{thebibliography}{11}

\bibitem{BergerTuraev2019}
P.~Berger and D.~Turaev,
\emph{On Herman's positive entropy conjecture},
Advances in Mathematics \textbf{349} (2019), 1234--1288.

\bibitem{Berry1981}
M.~V.~Berry,
\emph{Regularity and chaos in classical mechanics, illustrated by three deformations of a circular `billiard'},
European Journal of Physics \textbf{2} (1981), no.~2, 91--102.

\bibitem{BialyMironov2022}
M.~Bialy and A.~E.~Mironov,
\emph{The Birkhoff--Poritsky conjecture for centrally-symmetric billiard tables},
Annals of Mathematics (2) \textbf{196} (2022), no.~1, 389--413.

\bibitem{Donnay1991}
V.~J.~Donnay,
\emph{Using integrability to produce chaos: billiards with positive entropy},
Communications in Mathematical Physics \textbf{141} (1991), no.~2, 225--257.

\bibitem{Lazutkin1973}
V.~F.~Lazutkin,
\emph{The existence of caustics for a billiard problem in a convex domain},
Mathematics of the USSR-Izvestiya \textbf{7} (1973), no.~1, 185--214.

\bibitem{LiveraniWojtkowski1995}
C.~Liverani and M.~P.~Wojtkowski,
\emph{Ergodicity in Hamiltonian systems},
Dynamics Reported (New Series), vol.~4, Springer-Verlag, Berlin, 1995, pp.~130--202.

\bibitem{Lopac2002}
V.~Lopac, I.~Mrkonji\'c, and D.~Radi\'c,
\emph{Chaotic dynamics and orbit stability in the parabolic oval billiard},
Physical Review E \textbf{66} (2002), no.~3, 036202, 7~pp.

\bibitem{Markarian1988}
R.~Markarian,
\emph{Billiards with Pesin region of measure one},
Communications in Mathematical Physics \textbf{118} (1988), no.~1, 87--97.

\bibitem{Moser1962}
J.~Moser,
\emph{On invariant curves of area-preserving mappings of an annulus},
Nachr.\ Akad.\ Wiss.\ G\"ottingen Math.-Phys.\ Kl.~II (1962), 1--20.

\bibitem{KamphorstCarvalho2005}
S.~Oliffson Kamphorst and S.~Pinto-de-Carvalho,
\emph{The first Birkhoff coefficient and the stability of 2-periodic orbits on billiards},
Experimental Mathematics \textbf{14} (2005), no.~3, 299--306.

\bibitem{Wojtkowski1986}
M.~P.~Wojtkowski,
\emph{Principles for the design of billiards with nonvanishing Lyapunov exponents},
Communications in Mathematical Physics \textbf{105} (1986), no.~3, 391--414.

\end{thebibliography}
\end{document}